\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,fullpage,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tabularx,enumitem,xcolor,tikz}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{RGB}{18,59,115}
\colorlet{Ink}{ink}
\definecolor{Teal}{RGB}{0,105,101}
\definecolor{Slate}{RGB}{65,78,94}
\colorlet{Foam}{Teal!7}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem*{upperresultagain}{Theorem~\ref{thm:upper}}
\newtheorem*{lowerresultagain}{Theorem~\ref{thm:lower}}
\newcommand{\Ext}{\mathcal E}
\usepackage[numbers,square,sort]{natbib}
\usepackage[colorlinks=true,allcolors=ink]{hyperref}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\usepackage[capitalize,nameinlink,noabbrev]{cleveref}

\newcommand{\sep}{\mathord{\#}}
\newcommand{\eps}{\varepsilon}
\newcommand{\zero}{\mathbf{0}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\boxproblem}[3]{%
  \begin{center}\fbox{\begin{minipage}{.96\linewidth}
  \smallskip\textsc{#1}\par\smallskip
  \begin{tabularx}{\linewidth}{@{}lX@{}}
  \textbf{Input}& #2\\
  \textbf{Task}& #3\end{tabularx}\smallskip
  \end{minipage}}\end{center}}
\setlist{leftmargin=*,itemsep=3pt,parsep=1pt,topsep=5pt}
\title{Compiling NFAs to regex circuits in weakly subcubic time}
\author{Soh Kumabe\thanks{CyberAgent, Inc., Tokyo, Japan. Email: \texttt{kumabe\_soh@cyberagent.co.jp}.}
\and Yuya Uezato\thanks{CyberAgent, Inc., Tokyo, Japan, and National Institute of Informatics, Tokyo, Japan.\newline Email: \texttt{uezato\_yuya@cyberagent.co.jp}.}}
\date{}
\hypersetup{pdfauthor={Soh Kumabe and Yuya Uezato},
pdftitle={Compiling NFAs to regex circuits in weakly subcubic time}}

\begin{document}
\maketitle

\begin{abstract}
We give a deterministic algorithm that converts an $n$-state nondeterministic
finite automaton over a fixed alphabet into an equivalent regular expression with
shared subexpressions in $O(n^3/(\log n)^{3/4})$ time, improving the
classical $O(n^3)$ bound.
For some binary automata, every such expression requires
$\Omega(n^3/(\log n)^{3/2})$ gates, even with unrestricted sharing.
\end{abstract}

\noindent\textbf{AI use.}
GPT-6.3 Astra simplified the proofs of \Cref{thm:upper,thm:lower}.
GPT-6 revised the manuscript.

\section{Introduction}\label{sec:intro}

A \emph{regex circuit} is a regular expression in which subexpressions
can be shared. Each letter, constant, binary union, binary concatenation,
and Kleene star counts as one gate, however often it is used.

\boxproblem{NFA to regex circuit}
{An $n$-state nondeterministic finite automaton (NFA) over a fixed
alphabet.}
{Construct a regex circuit that is language-equivalent to the NFA.}

\newcommand{\upperresult}{%
For every fixed finite alphabet, we can deterministically convert an
$n$-state NFA, possibly with $\eps$-transitions, into an equivalent
regex circuit in time and size
\[
  O\!\left(\frac{n^3}{(\log n)^{3/4}}\right).
\]
}
\begin{theorem}\label{thm:upper}
\upperresult
\end{theorem}

\newcommand{\lowerresult}{%
For every sufficiently large $n$, there is a strongly connected binary
NFA with at most $n$ states, $\Theta(n^2)$ transitions, one initial
state, one final state, and no $\eps$-transitions such that every
equivalent regex circuit has size
\[
  \Omega\!\left(\frac{n^3}{(\log n)^{3/2}}\right).
\]
}
\begin{theorem}\label{thm:lower}
\lowerresult
\end{theorem}

Kleene's construction for converting an NFA to a regular
expression~\cite{Kleene56,MY60}, Warshall's algorithm for transitive
closure~\cite{Warshall62}, and Floyd's algorithm for all-pairs shortest
paths (APSP)~\cite{Floyd62} follow the same dynamic programming
scheme~\cite[Section~2.1.4, Remarks~R15--R16]{Aho14}.
Each step admits one more internal vertex and updates all pairs of
endpoints.

For each pair, Floyd's algorithm stores the minimum weight of an
allowed walk. Kleene's construction stores the set of labels of all
such walks. A star accounts for repeated visits to the newly admitted
vertex (see \Cref{matrices}). Floyd's algorithm takes $O(n^3)$ time.
By sharing intermediate expressions, Kleene's construction produces a
circuit with $O(n^3)$ gates in $O(n^3)$ time~\cite[Section~9.8]{Erickson16}.
\Cref{thm:upper} saves a factor of $(\log n)^{3/4}$ in both time and size.

For APSP, a polynomial speedup is possible.
Alman and Vassilevska Williams~\cite[Theorem~2]{AVW26} solved APSP
deterministically in $O(n^{2.9995})$ time on the word RAM for directed
$n$-vertex graphs with polynomially bounded integer weights and no
negative cycles.

\begin{quote}
\bfseries\boldmath
Can we also compile an $n$-state NFA to an equivalent regex circuit
in truly subcubic time, $O(n^{3-\delta})$ for some constant $\delta>0$?
\end{quote}

\Cref{thm:lower} rules this out. For some binary NFAs, writing down
any equivalent circuit already requires $\Omega(n^3/(\log n)^{3/2})$
time on a word RAM. Over the binary alphabet, the ratio between
our bounds is $O((\log n)^{3/4})$.
The optimal logarithmic saving remains open.

\paragraph{Path Problems \& APSP.}
For graphs with nonnegative edge weights, Fredman~\cite{Fredman76}
gave an APSP algorithm running in
$O(n^3(\log\log n/\log n)^{1/3})$ time. For real weights,
Williams~\cite{Williams14} gave a randomized algorithm that runs in
$n^3/2^{\Omega(\sqrt{\log n})}$ time on the real RAM and is correct
with high probability. Both speedups are subpolynomial.

Alman and Vassilevska Williams~\cite[Theorems~2 and~35]{AVW26} obtained
truly subcubic algorithms for graphs without negative cycles.
For real weights, their Las Vegas algorithm takes $O(n^{2.998})$
expected time on the real RAM. For polynomially bounded integer
weights, their deterministic algorithm takes $O(n^{2.9995})$ time on
the word RAM. Saha and Ye~\cite[Theorem~1.3]{SY26} subsequently
gave a deterministic $\widetilde O(n^{2.9964})$-time algorithm for
min-plus multiplication of matrices with entries in the same integer
range. Repeated squaring gives this bound for APSP as well, since
$\widetilde O$ hides polylogarithmic factors.

Tarjan~\cite{Tarjan81a,Tarjan81b} studied the computation of
expressions for paths in a directed graph. In program analysis,
a letter typically names an edge of the control-flow graph, so a
word specifies the entire path~\cite{CBKR19,KRC21}.
Mahr~\cite[Theorem~5.11]{Mahr82} proved cubic lower bounds for
computing all-pairs path functions over positive semirings using
addition and multiplication. Such a computation must work for
every assignment of values to the edges. In our problem the circuit may
depend on the labels of the given automaton and use star gates.
It need only describe the language accepted by the NFA.

\paragraph{Straight-line programs.}
Listing the gates used by the output in topological order gives a
straight-line program for regular expressions in the sense of Geffert,
Mereghetti, and Palano~\cite{GMP10}. Each instruction gives one gate.
Our size measure is the length of the program, with no bound on
its fan-out~\cite[Section~2]{JMMP21}.
Jakobi, Meckel, Mereghetti, and Palano~\cite[Theorem~7]{JMMP21}
proved that for an alphabet $\Gamma$ and fresh separators $\#,\$$,
the language $\{(\#u)^i\$ : u\in\Gamma^h,\ i\ge 1\}$ requires at least
$|\Gamma|^h$ instructions. Their proof uses substitution to show
that different words $u$ require different star gates.
An NFA for the same language also needs at least $|\Gamma|^h$ states.
Indeed, cut an accepting walk for $(\#u)^2\$$ after the first copy
of $\#u$. If two different words gave the same state at the cut,
we could concatenate the prefix for one with the suffix for the other.
For \Cref{thm:lower} we need many more gates than states.

\paragraph{Expression trees.}
Ehrenfeucht and Zeiger~\cite{EZ76} proved an exponential lower bound
on the number of letter occurrences in a regular expression for a
path language with a distinct letter for each edge.
Gelade and Neven~\cite[Section~3]{GN12} encoded the edge labels of a
variant of this language over four letters. Gruber and Holzer~\cite{GH08} proved a $2^{\Omega(n)}$
lower bound even for $n$-state binary deterministic automata.
For the same class of automata, Gruber and Holzer~\cite{GH13} gave
an elimination order yielding expressions of size $O(1.742^n)$.
See also their survey~\cite{GH14}.

Unfolding an $s$-gate circuit gives a tree of depth at most $s-1$
with at most $2^s-1$ nodes. This bound is tight. In the example of
Geffert et al.~\cite[Example~3]{GMP10}, $X_0=a$ and
$X_{i+1}=X_iX_i$ for $0\le i<d$.
The $d+1$ gates give the singleton $\{a^{2^d}\}$.
Every expression tree for this language needs $2^d$ letter leaves,
since a star contributing a nonempty word would allow a longer word.
Thus even an exponential lower bound for trees gives only a linear
gate bound by unfolding.

\paragraph{Finite languages.}
Gruber and Johannsen~\cite{GJ08} proved that for finite languages
the worst-case tree size is $n^{\Theta(\log n)}$, with the lower
bound attained over two letters. Cseresnyes and Seiwert~\cite{CS22}
gave a method for proving lower bounds for languages of words of
one length via monotone arithmetic formulas.
For circuits two elementary arguments suffice. Counting languages~\cite{DKS02} gives a
lower bound of $\Omega(n^2/\log n)$ gates, and tabulating subset
unions~\cite{ADKF70} gives the matching upper bound
(\Cref{finite}). The same tabulation will let us extend a walk
by one edge in the proof of \Cref{thm:upper}.

\subsection{Proof ideas}

\paragraph{How can we avoid a full matrix product?}
We build a table $F$ of languages between pairs of states. Every word
in an entry labels a walk between these states. We color the states
and require $F$ to include all walks visiting few colors, however long
these walks are. A second table $Z$ will cover a middle portion of
every walk that visits many colors. The portions on either side visit
few colors each, so the full table of walk languages factors as
$F(I+Z)F$. Once the initial states are fixed, we need only multiply
a row by each of these three tables. This costs $O(n^2)$.

\paragraph{How do we build the two tables?}
Consider first a walk using few colors. We can skip from any position
to the last occurrence of its color if we have already computed the
languages of the skipped portions. These are returns to the same
color, possibly at a different state. Between successive visits to a
color the interior uses fewer colors, which gives an induction for
computing the returns. What remains after the skips is a simple path
of colors. We grow it from the middle out. Moving the right endpoint
while the left one stays fixed takes a row update. By choosing where
to pause on one side, many paths can share the updates on the other.

On a walk visiting many colors we can choose where to join successive
portions. We use several small sets of states. Most sets work at any
one join, but a single set need not work throughout the walk. We
split the sets into two families and first handle the parts of the
walk where the left family suffices. These parts then serve as
connections between the remaining parts, which the right family can
handle. This gives a recursive construction of $Z$.

\paragraph{Why can the smallest equivalent circuit have nearly cubic size?}
A binary NFA has only $O(n^2)$ bits of transition data. We must show
why a circuit can be forced to spend many gates on the same bit.
In \Cref{machine} we assign a random bit to each ordered pair of
ports. A port consists of a state called a root and a short index.
A jump reads the indices of its two ports and their bit. Tests
on either side of the jump force the two roots.

Consider nested subexpressions in a derivation of such a word.
As their right endpoints pass the jump, their left endpoints can
be many tests away. These distant tests restrict which gates can
occur. We record the parts of the jump contributed by successive
gates as edge labels in a graph. Substitution lets us read the
bit along any walk spelling a jump, even when its edges come from
different derivations. We vary the distant tests and count how
many graphs can use each gate. Together the graphs must report
many more bits than there are entries in the table, counting the
same entry once for each graph that reports it.

\paragraph{Organization.}
\Cref{model} introduces the circuit model and two basic constructions.
\Cref{upper,machine} prove \Cref{thm:upper,thm:lower}, respectively.
The proofs are independent.

\section{Preliminaries}\label{model}

All logarithms have base two. Write $[d]=\{1,\ldots,d\}$.
We use a word RAM with $\Theta(\log n)$-bit words large enough
to address all gates. A transition is given once, either in a list
or in the Boolean adjacency matrix for its label. A gate record
consists of its type and at most two operand indices, or a leaf label.
We count both the time to construct the circuit and the time to write it.

\subsection{Automata and regex circuits}\label{derivations}

An NFA over $\Sigma$ consists of a finite set of states, two subsets
of initial and final states, and directed edges
$v\xrightarrow{a}w$ with $a\in\Sigma\cup\{\eps\}$.
The label of a walk is the concatenation of its edge labels.
The empty walk at any state has label $\eps$. The NFA accepts the
labels of walks from an initial state to a final state. A binary
NFA has $\Sigma=\{0,1\}$.
A walk of $d$ edges has positions $0,\ldots,d$, one per state visit.
For $0\le i\le j\le d$ its \emph{portion} $[i,j]$ goes from the visit
at $i$ to the visit at $j$. Consecutive portions share their common
endpoint. Their labels concatenate.

A regex circuit is a directed acyclic graph with a designated output gate.
A circuit and an NFA are \emph{equivalent} if the language denoted by
the output gate is exactly the language accepted by the NFA.
The leaves $\zero,\one,a$ of a regex circuit denote
$\varnothing,\{\eps\},\{a\}$, respectively, for $a\in\Sigma$.
In particular, $\one$ differs from the binary letter $1$.
Write $X+Y$ for union, $XY=\{xy:x\in X,\ y\in Y\}$ for concatenation,
and $X^*=\bigcup_{i\ge 0}X^i$ for Kleene star, where $X^0=\one$
and $X^{i+1}=X^iX$. We call a concatenation a product.
The same gate may supply both operands of a product.

\paragraph{Substitution.}
A derivation of a word at a gate chooses a word at a leaf, one
operand at a union, both operands in order at a product, and a finite
list of operand derivations at a star. Each occurrence of a gate
makes its choices independently. If a derivation of $xyz$ uses a gate
for the indicated occurrence of $y$, we can replace that subtree
by a derivation of any word $y'$ at the same gate. This gives a
derivation of $xy'z$, even if $y$ or $y'$ is empty.
For instance, with $X=a+b$ we can derive $ab$ at $XX$ and replace
the first occurrence alone to obtain $bb$.

\subsection{Matrices of languages}\label{matrices}

A \emph{table} is a matrix of languages represented by gates of a
common circuit. Write $X[S,T]$ for the submatrix on rows $S$ and
columns $T$, $X_{v,*}$ for row $v$, and $X_{*,w}$ for column $w$.
Containment and addition are entrywise. We use the standard matrix
operations over languages~\cite{Lehmann77,Kozen94},
\[
 (XY)_{ij}=\sum_p X_{ip}Y_{pj},\qquad
 A^0=I,\quad A^{j+1}=A^jA,\quad A^*=\sum_{j\ge 0}A^j.
\]
Here $A$ is square and $I$ has $\one$ on the diagonal and $\zero$
elsewhere. Thus $(A^*)_{ij}$ consists of the labels of walks from $i$
to $j$ when each step from $v$ to $w$ can read any word in $A_{vw}$.

\paragraph{The cubic construction.}
Let $C^S_{ij}$ denote the language of walks from $i$ to $j$ with
all internal vertices in $S$. For $p\notin S$ we have
\begin{equation}\label{eq:kwf}
 C^\varnothing=I+A,\qquad
 C^{S\cup\{p\}}_{ij}=C^S_{ij}+C^S_{ip}(C^S_{pp})^*C^S_{pj}.
\end{equation}
A walk with an internal visit to $p$ splits at all such visits,
and every product on the right gives an allowed walk.
Admitting one vertex at a time and sharing the old entries gives
the star of a $d\times d$ table in $O(d^3)$ time and gates.
The same update eliminates $p$ when only the remaining endpoints
are needed~\cite{BM63}.

\paragraph{The accepted language.}
For an NFA, let $A_{ij}$ contain the labels of its edges from $i$
to $j$. Let $\iota$ be the row with $\one$ on initial states and
$\zero$ elsewhere, and let $\phi$ be the analogous column for final
states. The language is $\iota A^*\phi$. Given a factorization
$A^*=X_1\cdots X_c$ into a constant number of tables, we compute
$(((\iota X_1)X_2)\cdots X_c)\phi$ in $O(n^2)$ additional time
and gates. We never need to form the product of the tables.

\paragraph{Example.}
In \Cref{fig:compile}, let $X=a^*b$. Only $p$ and $q$ can occur
internally on a walk from $s$ to $t$. Admitting $p$ and then $q$
in~\eqref{eq:kwf} gives
\[
 C^{\{p\}}_{sq}=aX,\qquad C^{\{p\}}_{qq}=\one+bX,\qquad
 C^{\{p,q\}}_{st}=a+(aX)(bX)^*a.
\]
The walk $s,p,q,p,p,q,t$ spells $(a\,b)(b\,ab)a$.
It uses $b$ at the first occurrence of $X$ and $ab$ at the second.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  vertex/.style={circle,draw=Ink,thick,minimum size=6.7mm,inner sep=0pt,text=Ink},
  endstate/.style={vertex,double=white,double distance=1.3pt},
  panel/.style={anchor=west,text=Ink,font=\small\bfseries,inner sep=0},
  arr/.style={-{Stealth[length=1.75mm,width=1.4mm]},draw=Slate,line width=.72pt},
  lab/.style={font=\small,inner sep=1.6pt},
  gate/.style={rounded corners=2.5pt,draw=Ink!80,line width=.65pt,fill=white,
           minimum height=7.6mm,inner xsep=4pt,inner ysep=2pt,font=\small,text=Ink},
  shared/.style={draw=Teal,line width=1.12pt},
  leaf/.style={gate,minimum width=7mm,fill=Ink!6}]
\node[panel] at (0,3.48) {(a)\enspace Input NFA};
\node[panel] at (8.12,3.48) {(b)\enspace After eliminating $p$};
\draw[Slate!32] (7.74,.1) -- (7.74,3.62);
\node[vertex] (s) at (.89,1.47) {$s$};
\node[vertex] (p) at (2.92,1.47) {$p$};
\node[vertex] (q) at (4.96,1.47) {$q$};
\node[endstate] (t) at (6.93,1.47) {$t$};
\draw[arr] (0,1.47)--(s);
\path[arr] (s) edge node[lab,above] {$a$} (p)
           (p) edge[loop above,min distance=7mm,looseness=6] node[lab,above] {$a$} (p)
           (p) edge[bend left=27] node[lab,above] {$b$} (q)
           (q) edge[bend left=27] node[lab,below] {$b$} (p)
           (q) edge node[lab,above] {$a$} (t);
\draw[arr] (s.south) .. controls +(.8,-1.29) and +(-.8,-1.29) ..
    node[lab,below] {$a$} (t.south);
\node[vertex] (s2) at (9.02,1.47) {$s$};
\node[vertex] (q2) at (11.99,1.47) {$q$};
\node[endstate] (t2) at (14.96,1.47) {$t$};
\draw[arr] (8.12,1.47)--(s2);
\path[arr,shared] (s2) edge node[lab,above,text=Teal] {$aX$} (q2)
            (q2) edge[loop above,min distance=7mm,looseness=6] node[lab,above,text=Teal] {$bX$} (q2);
\draw[arr] (q2)--node[lab,above] {$a$} (t2);
\draw[arr] (s2.south) .. controls +(.8,-1.29) and +(-.8,-1.29) ..
    node[lab,below] {$a$} (t2.south);
\draw[Slate!32] (0,-.35)--(15.47,-.35);
\node[panel] at (0,-.79) {(c)\enspace Output circuit after eliminating $q$};
\begin{scope}[yshift=-5.32cm]
\node[leaf] (a) at (.39,2.64) {$a$};
\node[leaf] (b) at (.39,.55) {$b$};
\node[gate] (u) at (2.25,1.95) {$U=a^*$};
\node[gate,shared,fill=Foam,text=Teal] (x) at (4.42,1.48) {$X=Ub$};
\node[gate] (e) at (6.57,2.53) {$E=aX$};
\node[gate] (l) at (6.57,.55) {$L=bX$};
\node[gate] (z) at (8.63,.55) {$Z=L^*$};
\node[gate] (v) at (10.52,1.48) {$V=EZ$};
\node[gate] (y) at (12.49,1.48) {$Y=Va$};
\node[gate,fill=Ink,text=white] (r) at (14.62,1.48) {$R=a+Y$};
\draw[arr] (a) -- (u);
\draw[arr] (u) -- (x);
\draw[arr] (b) -- (x);
\draw[arr] (b) -- (l);
\draw[arr] (a.east) -- (e.west);
\draw[arr,rounded corners=3pt] (a.40) -- (1.04,3.28) -| (y.north);
\draw[arr,rounded corners=3pt] (a.north) -- (.39,3.81) -| (r.north);
\draw[arr,shared] (x) -- (e);
\draw[arr,shared] (x) -- (l);
\draw[arr] (l)--(z);
\draw[arr] (e) -- (v);
\draw[arr] (z) -- (v);
\draw[arr] (v) -- (y);
\draw[arr] (y) -- (r);
\end{scope}
\end{tikzpicture}
\caption{Eliminating $p$ gives the labels $aX$ and $bX$ in (b).
The two products share the gate for $X=a^*b$ in (c).
Arrows point from operands to results. The formulas give the operand order.}\label{fig:compile}
\end{figure}

\subsection{Tabulating subset unions}\label{tab}

\begin{lemma}\label[lemma]{tabulation}
Let $A$ be the transition matrix of an $n$-state NFA over a fixed
alphabet. After $O(n^2)$ preprocessing, we can compute $XA$ for
any row $X$, or $AY$ for any column $Y$, in $O(n^2/\log n)$ time
and additional gates.
\end{lemma}
\begin{proof}
For $n\ge4$, partition the states into groups of $b=\lfloor(\log n)/2\rfloor$
states, allowing a shorter last group. For each target $j$, label $a$,
and group $B$, record the subset $S_{j,a,B}$ of states in $B$ with
an $a$-edge to $j$. Each subset fits in one word. Also record the
analogous successor sets. This takes $O(n^2)$ time.

Following the Four Russians method~\cite{ADKF70}, compute
$U_S=\sum_{i\in S}X_i$ for every subset $S$ of each group.
Starting with $U_\varnothing=\zero$, each new subset takes one
union with a single entry. Now
\[
                    (XA)_j=\sum_a\left(\sum_B U_{S_{j,a,B}}\right)a,
\]
where $\eps$ denotes $\one$ in the product. The total cost is
$O((n/b)(2^b+n))=O(n^2/\log n)$. For a column use successor
sets and prepend the letter.
\end{proof}

\begin{proposition}\label[proposition]{finite}
Among finite languages accepted by $n$-state NFAs over a fixed
alphabet of at least two letters, the largest minimum regex circuit
size is $\Theta(n^2/\log n)$.
\end{proposition}
\begin{proof}
Discard states on no accepting walk. Every edge inside a strongly
connected component has label $\eps$, since otherwise repeating a
cycle on an accepting walk would give words of unbounded length.
Contract the components and discard internal edges. This preserves
the language because any two states in the same component are
connected by an $\eps$-walk.

Process the resulting acyclic graph in topological order. Let $X_j$
be the language of walks from an initial vertex to $j$. It is the
union of $X_i a$ over all edges $i\xrightarrow{a}j$, with an additional
summand $\one$ if $j$ is initial. Partition the vertices in this order into
groups of $b=\lfloor(\log n)/2\rfloor$ as in \Cref{tabulation}. As soon as a
group is complete, tabulate its subset unions. For each $j$,
all earlier groups together cost $O(n/b)$ gates, and the earlier
vertices in its own group cost $O(b)$ gates by direct summation.
Including tabulation and the final union over accepting vertices,
this gives $O((n/b)2^b+n^2/b+nb)=O(n^2/\log n)$ gates.

For the converse, we use the binary NFAs of Domaratzki, Kisman, and
Shallit~\cite[proof of Theorem~16(b), p.~482]{DKS02}.
On the chain $0,\ldots,n-1$
of edges labeled $0$, take $0$ as initial and $n-1$ as final.
Independently add any forward edges labeled $1$. For $i<j$ the
word $0^i1\,0^{n-1-j}$ is accepted exactly when the $1$-edge from
$i$ to $j$ is present. This gives $2^{\binom n2}$ finite languages.
Listing the gates and operands in topological order describes a
circuit of size at most $s$ in $O(s\log(s+1))$ bits. Hence some
language needs $\Omega(n^2/\log n)$ gates.
\end{proof}

\section{The upper bound}\label{upper}

\begin{upperresultagain}
\upperresult
\end{upperresultagain}

Let $A$ be the transition matrix from \Cref{matrices}. A table is
\emph{sound} if every word in each entry labels a walk between the
corresponding states. It \emph{covers} a walk if the entry at its
endpoints contains its label. Every product below matches the actual
states at a cut. Thus sums, products and stars preserve soundness.
We will construct sound tables $F,Z$ such that
\[
                         A^*=F(I+Z)F.
\]
We use the number of colors on a walk to decide which portions $F$
must cover. For an integer $k$ specified later, $F$ covers all walks
on at most $k$ colors. \Cref{sec:action,sec:returns} construct $F$,
and \Cref{sec:join} constructs $Z$. Choices of positions on a walk
are used only to prove coverage.

Put $H=\lceil\log(2n)\rceil$, $P=\lceil\log(2H)\rceil$ and $G=H^2$.
Assume $n$ sufficiently large and divide the states as evenly as possible
into $G$ colors. For bounded $n$ use~\eqref{eq:kwf}. We use the following
sampling fact both to extend paths and to join portions of walks.

\begin{lemma}[Samples]\label[lemma]{samples}
Fix $\rho=1/1000$. For $1\le t\le \min(M,\sqrt H)$ and $1\le m\le G$,
where $M\le G$, we can construct $m$ indexed subsets of $[M]$, each of
size $O(MP/t)$, such that each $t$-set meets all but at most
$\rho t$ of the samples.
The deterministic cost is $n^{o(1)}$.
\end{lemma}
\begin{proof}
Make $\lceil CMP/t\rceil$ independent uniform draws with replacement per
index. A witness consists of a $t$-set and $u=\lfloor\rho t\rfloor+1$
indices all missing it. The expected number is at most
$G^{t+u}\exp(-CPu)<1$ for a large constant $C$, since
$t+u\le 1001u$ and $\log G\le 2P$. Fix each draw to minimize
this conditional expectation~\cite{Raghavan88}. Each witness contributes
zero if already hit and $(1-t/M)^b$ otherwise, with $b$ relevant draws
left. Since the expectation never increases, the final count is zero. There are
$2^{O(tP)}=n^{o(1)}$ witnesses. The numbers of draws, choices per draw
and bits for exact arithmetic are polynomial in $H$, since a common denominator is $M$ raised to the total number of draws.
\end{proof}

\subsection{Extending both ends by equal distances}\label{sec:action}
Use color subscripts for blocks of a table.
For a step matrix $L$, write $X$ for a current table. A row action at a
color replaces its block row by that of $X(I+L)$. A column action replaces
its block column by that of $(I+L)X$. All other entries are retained.
Thus, with the current left color fixed, a row action advances the right
end one step. A column action at the right color advances the left end one
step backwards. Either action can be ignored because of $I$.

More precisely, write $x_0,\ldots,x_d$ and $y_0,\ldots,y_d$ for the two
sequences of colors in order outwards from a block $X_{x_0y_0}$.
Extending the block means including in the updated block at $(x_d,y_d)$
the product
\[
         L_{x_dx_{d-1}}\cdots L_{x_1x_0}\,X_{x_0y_0}\,
                     L_{y_0y_1}\cdots L_{y_{d-1}y_d}.
\]
In particular, the factors on the left still read the walk forwards.

\begin{lemma}[Equal extensions]\label[lemma]{ext}
For $1\le \ell\le\sqrt H$ a fixed schedule $\Ext(\ell)$ of
$O(GP\ell^{5/8})$ actions extends any entry of $X$ by any two compatible
paths of $L$-steps of equal length $d\le\ell$, one on each side, provided
that neither path repeats a color. The two paths may intersect.
\end{lemma}
\begin{proof}
Measure distances $(x,y)$ outwards from the entry, to the left and right
respectively. For bounded $\ell$, repeat a pass over all row colors
$\ell$ times and then do the same for columns. Otherwise put
\[
             B=\lfloor\ell^{3/8}\rfloor,\qquad g=B^2 .
\]
Take the base case large enough that $2g<\ell$. Include $\Ext(2g)$ for
$d\le 2g$. For $d>2g$ we realize
\[
                 (d,d)=(d-g,g)+(g,d-g).
\]
We describe the first phase. For the second phase interchange row
and column actions on the remaining paths. This keeps the order of
letters in every product.

Use \Cref{samples} with $M=G$ and $t=m=B$ to obtain
sets $S_1,\ldots,S_B$ of colors. Run two cycles through $j=1,\ldots,B$.
The stage at $j$ runs $\Ext(2B)$ and then performs $\lceil 2\ell/B\rceil$
consecutive column actions at each color in $S_j$. Finish with one more $\Ext(2B)$.

Partition the $g$ right-hand positions at distances $1,\ldots,g$ into $B$
consecutive blocks of $B$. Match the blocks to $B$ consecutive stages
by choosing a cyclic shift of the $B$ sets. A hit means that a block contains a color in its assigned set. Each block has $B$ distinct colors, so a uniform
shift misses it with probability at most $\rho$. Fix a shift with at least
$B/2$ hits. Two cycles contain the shifted stages in order. In each block
choose a position of a hit when possible and any position otherwise.

Starting at zero, use the call at the beginning of each selected stage
to reach the chosen position of its block. Use the final call to
reach $g$. Always move equally far on the left. Each move
is at most $2B$, and the recursive calls see contiguous parts of the two
simple paths. At the hits distribute $d-2g$ extra left steps among the
available column actions. Their total capacity is at least $\ell$.
Thus the left distance is $g+(d-2g)=d-g$, as claimed. All choices concern
only the proof of coverage.
At unselected stages keep the current entry. At each hit the right
color stays fixed throughout the extra column actions.

There are four cycles in the two phases. Each cycle uses at most
$B\cdot O(GP/B)\cdot O(\ell/B)$ column or row actions outside its
recursive calls. The action count satisfies
\[
 T(\ell)\le T(2B^2)+(4B+2)T(2B)+O(GP\ell/B).
\]
Under the proposed bound the recursive terms have powers $15/32$ and
$39/64$, both below $5/8$, so induction proves the bound. The samples
may be reused at equal scales and take $n^{o(1)}$ time to prepare.
\end{proof}

\subsection{Walks visiting few colors}\label{sec:returns}

Write $F_s$ for a sound table covering all walks with at most $s$ colors,
including both endpoint colors. For $F_1$ take the stars of the diagonal
blocks of $A$ and zero elsewhere. We give the step from $s$ to $2s$.

\paragraph{Returns.}
A return starts and ends at the same color $x$, possibly at different
states. We need only the diagonal blocks of the table of returns.
Compute $U=AF_s$ and $V=F_sA$ once. For each $x$ start with
$D_x^{(0)}=I$. For $0\le j<2s$ update all colors simultaneously by
\[
 D_x^{(j+1)}=\left(A_{xx}+
                  \sum_z U_{xz} D_z^{(j)} V_{zx}\right)^* .
\]
We claim that $D_x^{(j)}$ covers all returns at $x$ with at most $j$
colors. The claim is vacuous at $j=0$. Split a return with at most
$j+1$ colors at all visits to $x$. A single edge is in $A_{xx}$.
Otherwise, between consecutive visits the interior avoids $x$, so it
has at most $j\le 2s-1$ colors. List its first $s$ and last $s$
distinct colors, taking all if fewer. The two lists share a color $z$.

Cut at the first and last interior occurrences of $z$. The prefix
through the first $z$ is an edge followed by a walk on at most $s$
colors, so $U$ covers it. Similarly $V$ covers the suffix from the
last $z$. The middle is a return at $z$ with at most $j$ colors, so
induction applies. The star joins any number of such portions,
including zero.

For example, let $s=2$ and consider the color sequence
\[
            x\quad a\quad \boldsymbol b\quad a\quad
                 \boldsymbol b\quad c\quad x .
\]
The lists have color sets $\{a,b\}$ and $\{c,b\}$. The two cuts at
$b$ give $x,a,b$ for $U$, $b,a,b$ for the smaller return table,
and $b,c,x$ for $V$. The two visits to $b$ need not be at the same
state.

\paragraph{All walks on at most $2s$ colors.}
Let $D$ have the blocks $D_x^{(2s)}$ on its diagonal and zero
elsewhere. Skip from the current position to the last occurrence of
its color. If not done, take one edge and repeat. Each skip is
covered by $D$. After the initial skip, each edge and the skip
following it form a step of $L=AD$. Each edge leaves a color for
the last time, so the sequence of step endpoints, including the
starting color, is simple. It has at most $2s-1$ steps.

Start with the identity table and run $\Ext(s)$ of \Cref{ext} with
this $L$, obtaining $X$. Set
\[
                         F_{2s}=DX(I+L).
\]
Indeed, for $2e$ or $2e+1$ steps, cut the first $2e$ at their
midpoint. The identity at the actual midpoint state and the two
simple paths of length $e$ give coverage by $X$. The last factor
allows the odd step, and $D$ supplies the initial skip.

\paragraph{Cost.}
Multiplying a row or column by $D$ costs $O(n^2/G)$ by its block
structure. Apply $L$ one factor at a time, using \Cref{tabulation}
for $A$. An action on one color costs $O(n^3/(GH))$, since it updates
$O(n/G)$ rows or columns. Keep other entries in place. A whole
table multiplied by $A$, $D$ or $L$ on either side costs $O(n^3/H)$.
Each return iteration costs $O(G^2(n/G)^3)=O(n^3/G)$ including all
block stars. The initial stars cost $O(n^3/G^2)$.

Double up to the first power of two at least $k$, where
$2k\le\sqrt H$, and call the last table $F$. Summing over the
doublings, including the final product in each, gives
\begin{equation}\label{short}
          O\left(n^3\left(\frac{k}{G}+\frac{P k^{5/8}}{H}\right)\right).
\end{equation}

\subsection{Joining the pieces}\label{sec:join}

We now use small submatrices of $F$ to construct the middle factor.
Fix a positive integer $r$, let $K=2^d$ be the least power of two at
least $rP$, and set $k=(4d+4)r$. We will have $2k,K\le\sqrt H$ and
$d\le P$. By \Cref{samples} with $M=G,t=r,m=K$, choose $K$ sets of
colors. Let $A_i$ consist of all states of the colors in set $i$.
Thus $|A_i|=O(nP/r)$. Write
\[
                           Q_{ij}=F[A_i,A_j].
\]
We can refer directly to the corresponding entries of $F$.

\paragraph{Where can we cut?}
Fix a walk. End each window as soon as $r$ distinct colors have
occurred and start the next at the next position. Group every
$2d+2$ full windows into a \emph{piece}, leaving a remainder of fewer
full windows and possibly an incomplete window. Any two consecutive
pieces, or the last piece and the remainder, use at most $k$ colors.

An index $i$ is good for a piece if $A_i$ meets every window of that
piece. For each piece and each good index $i$, fix one representative
position in $A_i$ per window for the entire recursion.
Between representatives at $i$ and $j$ in two distinct windows in
order within one piece, $Q_{ij}$ covers the intervening portion. This
also holds across consecutive pieces.

Set $\alpha=1/100$. A piece is \emph{rich} in a set of indices $S$
if at least a $1-\alpha$ fraction of $S$ are good for it. Every piece
is rich in $[K]$, since at most $(2d+2)\rho r\le\alpha K$ indices
miss one or more windows. Whenever we halve $S$, a piece rich in $S$
is rich in at least one half, by averaging.

\paragraph{From gaps to spans.}
Our procedure $\mathcal C_S$ works on a set $S$ of $2^a$ indices.
Start at $S=[K]$ and recursively halve the indices in order.
At the root, the first and last windows of a piece provide its
entry and exit. On descending one level, remove one window at
each end of each piece for the purpose of choosing these positions.
Thus at height $a$ we use the outermost two of the remaining $2a+2$
windows. For a good index $i$, the entry and exit are its representatives
in those windows. The definition of good always refers to the original
piece. For any good indices at the parent and child, even if they
are different, the positions in a piece satisfy
\[
  \text{parent entry}<\text{child entry}<\text{child exit}<\text{parent exit}.
\]

For each $i\in S$ the input $X_i$ and the output of $\mathcal C_S$
are tables on $A_i\times A_i$. Consider any nonempty ordered sublist
of pieces rich in $S$. Omitted pieces need not be rich in $S$.
A \emph{gap} goes from the exit of a piece to
the entry of the next piece in the sublist. It includes everything in
between, even omitted pieces. The \emph{span} goes from the entry of
the first piece to the exit of the last. For either portion an index
succeeds if it is good for both endpoint pieces and its table covers
the portion at its representatives. We prove the following guarantee.
\begin{quote}
If for each gap a fraction at least $1-3\alpha$ of $S$ succeeds
on input, at least half of $S$ succeeds for the span on output.
\end{quote}
Here and below the successful indices can differ from gap to gap.
The circuit is fixed independently of the walk and the sublist.

At a leaf $S=\{i\}$ return $Q_{ii}(X_i Q_{ii})^*$. All pieces and
all gaps in the sublist work at $i$. The initial $Q_{ii}$ reads
the first piece from entry to exit. Each repetition reads a gap
and the following piece.

\paragraph{Changing indices.}
For each parent and child use a bipartite graph between copies of
their index sets. In either direction, any half or more of the
source indices must have neighbors at all but an $\alpha$ fraction
of the target indices. For parent $S$ and child $J$, take one
sample in $S$ for each vertex of $J$ as its neighborhood, using
\Cref{samples} with $t=\lceil\alpha |S|\rceil$. Any $t$ parent
indices miss at most $\rho t\le 2\rho |J|$ child indices.
This proves the forward property. Conversely, no half of $J$ can
miss $t$ indices of $S$, by the same inequality. This uses
$O(|S|P)$ edges.

For either direction, from $S_1$ to $S_2$, use the same operation
\[
       (\Phi_{S_1\to S_2}T)_j
          =\sum_{\substack{i\in S_1\\i\sim j}}Q_{ji}T_iQ_{ij}
                      \qquad(j\in S_2).
\]
Going down, we transfer a gap. Its new start is earlier and its
new end later. Going up, we transfer a span. Again its new start
is earlier and its new end later. In both directions the two added
portions lie in the endpoint pieces, between distinct windows in
the correct order. Thus $Q_{ji}$ and $Q_{ij}$ suffice even when
the gap contains arbitrarily many omitted pieces.

If at least half succeed before a transfer and both endpoint
pieces are rich in the target, the fraction of failures after the
transfer is at most $3\alpha$. At most a $2\alpha$ fraction are
bad at an endpoint, and at most an $\alpha$ fraction lack a
successful neighbor. Consequently a call to a
child $J$ surrounded by the two transfers,
\[
       \mathcal B_J(T)=
       \Phi_{J\to S}\bigl(\mathcal C_J(\Phi_{S\to J}T)\bigr),
\]
takes gaps with at least half success to a span with at most
$3\alpha$ failure, provided the pieces are rich in both $S$ and $J$.
This follows by induction on the height and includes a single piece,
for which the input condition is vacuous.

\paragraph{Combining the halves.}
Let the two children be $J$ and $J'$. All operations outside the
calls below are performed separately at each parent index. Compute
\begin{equation}\label{eliminatepieces}
\begin{gathered}
    Y=\mathcal B_J(X),\qquad W=\mathcal B_{J'}(X+XYX),\\
    \mathcal C_S(X)=Y+(I+YX)W(I+XY).
\end{gathered}
\end{equation}

For the proof, mark each piece of the chosen sublist left if it is
rich in $J$, and right otherwise. All runs and adjacencies below
refer to this sublist. Every right piece is rich in $J'$. By the child
guarantee, $Y$ covers the span of any nonempty run of left pieces
with failure at most $3\alpha$. This suffices if all pieces are left.

Between successive right pieces there is either one old gap or two
old gaps surrounding a nonempty run of left pieces. Hence $X+XYX$
covers each such gap with failure at most $9\alpha<1/2$, by adding
the three failure bounds. It follows that $W$ covers the span from
the first right piece through the last with failure at most $3\alpha$,
even if there is only one right piece.
If a left run precedes this span, prepend $YX$. If a left run follows
it, append $XY$. At a fixed index the cuts agree because we fixed
one representative per window. A union bound over at most five
factors gives failure at most $15\alpha<1/2$, proving the
guarantee. See \Cref{fig:join}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
  bridge/.style={draw=Ink,thick,-{Stealth[length=1.6mm]}},
  leftpiece/.style={draw=Teal,fill=Foam,minimum height=7mm,rounded corners=2pt},
  rightpiece/.style={draw=Ink,fill=Ink!5,minimum height=7mm,rounded corners=2pt}]
\foreach \x/\id in {0/a,5.6/b,11.2/c}{
  \node[leftpiece,minimum width=2.6cm] (\id) at (\x,0) {Left run};
  \node[text=Teal] at (\x,.64) {$Y_i$};
}
\foreach \x/\id in {2.8/u,8.4/v}{
  \node[rightpiece,minimum width=1.22cm] (\id) at (\x,0) {Right};
}
\foreach \x/\y in {a/u,u/b,b/v,v/c}
  \draw[bridge] (\x.east) -- node[above] {$X_i$} (\y.west);
\draw[Ink,thick] (2.19,-.49)--(2.19,-.65)--(9.01,-.65)--(9.01,-.49);
\node[below,text=Ink] at (5.6,-.65) {$W_i$};
\end{tikzpicture}
\caption{The two right pieces are connected by $X_iY_iX_i$. The
second call covers their entire span. The optional factors $Y_iX_i$
and $X_iY_i$ restore the two exterior runs.}\label{fig:join}
\end{figure}

\paragraph{Cost.}
A node $S$ uses $O(|S|P)$ products, additions or stars of tables of
side at most $O(nP/r)$. Each child is called once, with all uses
of its result sharing the same gates. Summing over $d+1$ levels costs
\begin{equation}\label{joincost}
           O\left(KP^2(nP/r)^3\right)=O(n^3P^6/r^2).
\end{equation}
There are only polynomially many sample constructions in $H$, taking
$n^{o(1)}$ time in total.

\begin{proof}[Proof of \Cref{thm:upper}]
At the root use $X_i=Q_{ii}$. On the full list of pieces each gap
fails for at most a $2\alpha$ fraction of the indices. Take $Z$ to be the union
of the root outputs, with entries outside their domains treated as
empty. We can accumulate this union by scanning just those domains.

If there is a full piece, $Z$ covers a portion from the first piece
to the last. Both exterior portions have at most $k$ colors, including
the possible remainder on the right. With no full piece, $F$ covers
the entire walk. Since $I\subseteq F$, these cases and soundness give
$A^*=F(I+Z)F$. By \Cref{matrices} we obtain a circuit for the accepted language with
$O(n^2)$ additional time and gates.

Choose $r=\lceil H^{8/21}\rceil$, balancing $r^{5/8}/H$ and $1/r^2$.
Then $k=O(rP)$, $2k,K\le\sqrt H$ and $d\le P$ for large $n$.
Combining~\eqref{short} and~\eqref{joincost} gives
$O(n^3P^6/H^{16/21})$. Since $16/21-3/4=1/84$ and $P^6=o(H^{1/84})$,
the claimed bound follows. All fixed rational powers can be rounded
by integer comparisons.
\end{proof}

\section{The lower bound}\label{machine}

\begin{lowerresultagain}
\lowerresult
\end{lowerresultagain}

We prove \Cref{thm:lower} using only \Cref{model}. We first
construct an NFA over a fixed alphabet. A jump reads a bit from
a table indexed by pairs of ports. We follow both ends of a
derived substring. As the right end crosses a jump, the left end
restricts which gates can occur. We use just these gates to
describe the jump bits, then count how often the same gates can
participate in such descriptions. All parameters in this section
are local to the lower bound.

\subsection{The auxiliary automaton}\label{automaton}

Fix a large integer $h$. Let $q=2^h$ and $t=\lceil\sqrt h\rceil$. A \emph{root} $G$
is an $h$-bit string, padded
with zeros to a $t\times t$ array. A \emph{port} $(G,i)$ adds an index
$i\in[t]$. We will force $\Omega(q^3)$ gates using $O(qt)$ states.

\paragraph{Choosing one table.}
We will choose a Boolean table $\tau$ on ordered pairs of ports.
A decoder maps a bit string to a set of reports. Each report gives
a cell and a proposed bit. A description is correct if every reported
bit agrees with $\tau$. Fix two decoding rules in advance, one for
rectangles below and one for labeled graphs in \Cref{describe,count}. They
know $h$ and cannot query $\tau$. Include a format bit and any
orientation information in the encoding. The empty description
reports nothing. We may require that every correct $B$-bit description
reports at most $4B$ distinct cells. Indeed for independent fair bits, a fixed string reporting
more cells is correct with probability at most $2^{-4B}$, and
$\sum_{B\ge1}2^B2^{-4B}<1$.

Write $\chi(G,F)=\tau((G,1),(F,1))$. A rectangle $A\times C$ of
constant $\chi$ has area $O(q)$. Our first decoding rule reads two
$q$-bit masks and the common bit, then reports all these cells.
This is the only property of $\chi$ we need.

\paragraph{Tests and jumps.}
Between two fixed distinct roots, taken as initial and final, accept
all walks made of the following moves, in any order. The test, jump
and separator alphabets are disjoint. Each symbol $T_d$ or $J_{c,d}$ with $c,d\in\{0,1\}$ is a
single letter and $i,j$ range independently over $[t]$.
\[
\begin{array}{rcll}
G &\xrightarrow{\ \ a^i T_{G_{ij}} b^j\ \ }&G& \text{test},\\
G &\xrightarrow{\ \ x^i J_{\chi(G,F),\,\tau((G,i),(F,j))} y^j\ \ }& F&
       \text{jump to any }F,\\
G &\xrightarrow{\quad\sep\quad}&G&\text{separator}.
\end{array}
\]
For tests and jumps separately, use an outgoing and an incoming
chain of length $t$ per root. A payload edge (a $T$ or $J$ letter)
connects depth $i$ on the outgoing chain to depth $j$ on the incoming
chain. Every state lies on a path between roots and any root can
jump to any other. The graph is strongly connected, has $q(1+4t)$
states and $\Theta(q^2t^2)$ edges. The test chains use $a$ on the
way out and $b$ on the way back, and the jump chains use $x$ and
$y$ respectively.
Write $L$ for the resulting language.

\paragraph{Why two bits on a jump?}
The first bit will restrict the possible roots at the ends of a
substring produced by one gate. The second will let us recover a
table entry from a sequence of gates. We will count how many times the table entries are
recovered in total, using gates compatible with the roots elsewhere
in the word.

\subsection{Where a derivation can cross a jump}\label{cuts}
Let $W_G$ be the concatenation of the $t^2$ tests of $G$ in row-major
order. Read between roots, $W_G$ forces root $G$, since the runs
of $a$ and $b$ determine both indices. Write $J(G,i;F,j)$ for
the entire jump word. A \emph{block} is
\[
                 W_G\ J(G,i;F,j)\ W_F .
\]

\paragraph{Witnesses.}
Set $p=10$. Choose arbitrary roots $X_0,\ldots,X_{p-1}$, with
repetitions allowed, and one ordered pair $(i,j)\in[t]^2$.
Block $B_k$ goes from $X_k$ to $X_{k+1}$, with subscripts taken
modulo $p$. Use the \emph{same} indices $i,j$ for every such jump.
Repeat the period $B_0,\ldots,B_{p-1}$ many times, putting a single
$\sep$ between successive blocks. Prepend a jump from the initial root to $X_0$ and append a
jump from $X_0$ to the final root, both with indices $1,1$.
These words are accepted. Only the witnesses have to follow this pattern.

A node of a derivation produces a substring, its \emph{yield}.
The two gaps immediately flanking it are its left and right
\emph{cuts}. A \emph{step} goes from a child to its parent.
A step can move the left cut to the left or the right cut to
the right, or leave both in place. All gaps after one separator and before
the next, including the two immediately adjacent gaps, belong to the
intervening block. Around an interior block $B_k$, write $\mathcal J$
for either neighboring jump. The two \emph{outside} test sequences
will certify the roots even if the entire contents of $B_k$ change.
\[
\cdots\ \mathcal J\
  \underbrace{\textcolor{Teal}{W_G}}_{\text{outside}}
  \ \sep\quad
  \underbrace{W_G\,J(G,i;F,j)\,W_F}_{B_k}
  \quad\sep\
  \underbrace{\textcolor{Teal}{W_F}}_{\text{outside}}
  \ \mathcal J\ \cdots
\]
Each outside sequence is flanked by a separator and a jump letter.
This matters, for instance, in reverse order, where the last $a$
of a reversed sequence could be read partway along a chain.
A change between test letters and either of the other alphabets
is possible only at a root. Hence in any accepted word
retaining these flanks the roots at the separators are $G$ and $F$.

\begin{lemma}[Crossing]\label[lemma]{lem:cross}
Given a circuit of size $s$ and a derivation of a witness with sufficiently many periods,
we can group star iterations and follow a chain
of child-to-parent steps, possibly reading the word in reverse, so that
the right cut moves from a block before some target block $k$ to one
after it. Every intermediate right cut is in $k$. Throughout, the yield
contains between two and eight separators and avoids the first and last.
\end{lemma}
\begin{proof}
Use the derivations of \Cref{derivations}. At a star, group its list
of iterations
into binary concatenations labeled by the same star, retaining empty
lists and singleton links. Any such group can be replaced by any
list at that gate. A parent gate and one of constantly many
child roles determine the child gate. In particular a star has
its original operand in a singleton link and the star itself as
both children of a binary grouping.

Mark the first and last separators. At each star isolate the iterations
containing a mark, keeping each intervening or exterior unmarked run
as one group. There are at most five groups. Combine them by a binary
tree, grouping within each run arbitrarily. This grouping is only for
selecting the crossing and imposes no restriction on later substitutions. Each path to
a mark follows at most $s$ original gates,
with at most four binary grouping steps and one singleton link
per star. Thus the two marked paths have length $O(s)$.
Consequently $O(s)$ subtrees off these paths cover all other separators.
Once the number of periods is a sufficiently large constant times
$s$, some such subtree contains at least five.

A minimal subtree inside it with at least five separators has at most
eight. A minimal descendant with at least two has exactly two.
Ascending between them gains at least three, hence at least two on
one side. Read toward that side. Choose the block between two successive
separators gained there. Start at the last right cut before this block
and stop at the first right cut after it. Call this chain of steps a
\emph{crossing} of block $k$.
It can consist of a single step.
\end{proof}

\subsection{Reading jumps by substitution}\label{describe}
Fix a circuit of size $s$ for $L$ and one repetition count
sufficient for \Cref{lem:cross}. For each tuple of $p$ roots and
two indices choose one derivation and one crossing. All cut classes
and graphs below use these same choices.

For a crossing in reverse order read products and words backwards.
The root list then has entries $X_{-r}$ in position $r$ modulo $p$,
and a jump reads $y^j J_{c,d} x^i$. We always index roots and blocks
in reading order, transposing the cell back when reporting. This convention is
unambiguous since a whole number of
periods is used. The extra jumps exchange roles.
Number the blocks consecutively from zero in this order. Compare
block numbers before reducing subscripts of $X$ modulo $p$.

\paragraph{A cut restricts two roots.}
Fix a gate, orientation and cut side (left or right). Group occurrences by
the block offset of that cut relative to $k$, whether the cut precedes
the block's jump payload, and the first bit $c$ of that payload. There are
constantly many classes since the largest yield spans at most eight
separators and contains $B_k$. Within a \emph{cut class}, all possible ordered
root pairs of the cut block lie in a rectangle of area $O(q)$.

Indeed insert one occurrence's yield into the other occurrence's
outer context. At a right cut this takes the left part of the block
from the yield and the right part from the context. At a left cut
the roles are exchanged. The yield spans at least two separators, so
on its side it retains the adjacent block and hence the outside test.
The context retains the outside test on its side. Both tests retain
their flanks. The two cuts are on the same side of their respective payloads, so
the mixed block has exactly one $J$ letter with first bit $c$.
The result is accepted by substitution at the fixed gate. Only a jump can change
the root, so it joins the two forced roots. Every left root
can thus be paired with every right root at the same $\chi$ bit.
In reverse order use the transposed rectangle.

\paragraph{A walk reports a cell.}
Fix the orientation, target residue $k\bmod p$ and the $p-2$ roots
other than $X_k,X_{k+1}$. Build a graph by pooling all crossings for
these choices, over both missing roots and both indices. Use a source,
a sink and one vertex per gate occurring internally on these chains.
If the successive gate labels of a crossing are $g_0,\ldots,g_m$,
its walk goes from the source through $g_1,\ldots,g_{m-1}$ in order
to the sink. Use one edge per ascending step, as follows.
\begin{itemize}
\item Keep the part newly added on the right \emph{within block $k$},
erasing all test letters. This leaves a fragment of the target jump,
possibly empty.
\item Supply $X_k$ on the first step and $X_{k+1}$ on the last.
A single step may supply both. See \Cref{fig:trace}.
\end{itemize}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
 nodeg/.style={draw=Ink,fill=white,text=Ink,rounded corners=2pt,inner sep=4pt},
 arr/.style={draw=Slate,-{Stealth[length=1.7mm]},thick}]
\foreach \l/\r/\z in {0/1.8/W_G,1.8/2.4/\sep,2.4/4.1/W_G,9.5/11.2/W_F,11.2/11.8/\sep,11.8/13.6/W_F}{
 \draw[draw=Slate] (\l,0) rectangle (\r,.68);
 \node at ({(\l+\r)/2},.34) {$\z$};
}
\foreach \l/\r/\z in {4.1/5.9/x^i,5.9/7.7/{J_{c,d}},7.7/9.5/y^j}{
 \draw[draw=Teal,fill=Foam] (\l,0) rectangle (\r,.68);
 \node[text=Teal] at ({(\l+\r)/2},.34) {$\z$};
}
\draw[Ink] (2.4,.79)--(2.4,.94)--(11.2,.94)--(11.2,.79);
\node[above,text=Ink] at (6.8,.94) {Target block $B_k$};
\node[text=Slate] at (.9,1.02) {Outside};
\node[text=Slate] at (12.7,1.02) {Outside};
\node[nodeg] (s) at (.9,-1.12) {Source};
\node[nodeg] (a) at (5,-1.12) {$g_1$};
\node[nodeg] (b) at (8.6,-1.12) {$g_2$};
\node[nodeg] (t) at (12.7,-1.12) {Sink};
\draw[arr] (s)--node[above,text=Teal] {$x^i$} node[below] {supply $G$} (a);
\draw[arr] (a)--node[above,text=Teal] {$J_{c,d}$} (b);
\draw[arr] (b)--node[above,text=Teal] {$y^j$} node[below] {supply $F$} (t);
\end{tikzpicture}
\caption{A three-step crossing. The internal right cuts lie just before
and just after $J_{c,d}$. Erasing the test letters leaves the three
shaded fragments. The outside tests force the roots $G$ and $F$.
Other crossings may split either unary run or add empty fragments.}
\label{fig:trace}
\end{figure}

Merge edges with identical endpoints, names and fragment. The graph
is finite since every fragment has length at most $2t+1$. The decoder
considers all source-to-sink walks. Given names $G,F$ in traversal
order, it reports bit $d$ for $((G,i),(F,j))$ if the fragments spell
$x^iJ_{c,d}y^j$ in forward order, and for $((F,i),(G,j))$ if they spell
$y^jJ_{c,d}x^i$ in reverse order, with $i,j\in[t]$. This test never
consults $\tau$. Tracking the first name and the word up to length
$2t+1$ reduces this to finite reachability even with cycles.

Every report is correct. A direct edge has its own witness. Otherwise
choose a witnessing step for each edge traversal. Start with the first
parent subtree. At each internal step insert the current subtree in the
indicated child slot and keep the resulting parent. Finally insert it
in the \emph{full context of the last child}, including its sibling and
the context of its parent. Gate labels match, so substitution preserves
acceptance.

The child on the first step spans at least two separators and ends
before the target. Hence its parent contains the whole preceding
block, the separator and the target prefix. The last context retains
the target suffix, the next separator and the following block. Thus
both outside tests keep their flanks and force the supplied roots.
Internal steps add letters on the left before the earlier separator
and on the right within the target. Erasing the test letters between the separators
therefore leaves exactly the concatenated fragments.

The separators are read at roots, so the intervening moves are
complete. The unique $J$ letter forces exactly one jump. All other
moves are tests, so erasing them preserves the jump indices and the
jump connects the two forced roots. Thus its bit $d$ is correct.

\subsection{Counting the reported cells}\label{count}
We count reports separately in each graph. A graph's index (orientation,
target residue and $p-2$ root names) and a reported cell together
recover all $p$ roots and both indices. The chosen crossing of each
tuple has a walk reporting its target cell. Thus the tuple maps injectively to a
graph and a cell
reported in it. The total number of distinct graph--cell pairs is at least
\[
   q^p t^2.
\]
In particular two different choices of graph index count separately
even if the graphs happen to be identical. Here the common choice
of $(i,j)$ matters. No other indices are
needed to recover a witness parameter tuple.

\paragraph{Records.}
Suppose $s<q^3$, as otherwise the lower bound holds.
Specify a step by its parent gate, child role, orientation, target
residue, indicators for the first and last steps, and cut classes at the child and
parent. Each child role fixes the child gate, so there are $O(s)$
specifications. For each specification in
one graph, keep one record per choice of the supplied names.
The record gives the edge endpoints, those names and the set of
all fragments that actually occur with this data. Since the possible fragments are
empty, unary strings,
or $x^u J_{c,d} y^v$ with $0\le u,v\le t$ (and the reversed forms),
a mask takes $O(t^2)$ bits. With gate numbers and names this is
$O(h)$ bits since $3h$ bits suffice per gate. Use fixed-width records
with flags distinguishing the source and sink and indicating which
names are supplied. Use the empty description for an empty graph.
The graph index is used only to count records. The decoder reads just the
record sequence and orientation, allowing any one of the marked
fragments on each traversal of an edge. The set of available walks
is unchanged.

\paragraph{One restriction per extra name.}
For a step write $f$ for the block of the parent's left cut and
$a,b$ for the blocks of the child and parent right cuts. We have
\[
                  f+2\le a\le k\le b,\qquad b-f\le 8.
\]
The child's left cut is no earlier than the parent's. Each separator
advances the block number by one, and the child spans at least two
separators, the parent at most eight. Only the first step has $a<k$,
and only the last has $b>k$. The relevant root positions $f,\ldots,b+1$ have distinct
residues modulo $10$. The following restrictions are the cut rectangles
from \Cref{describe}.
\begin{center}
\begin{tabular}{lll}
\hline
Condition & Extra name in the record & Restricted root pair\\
\hline
Always & None & $(X_f,X_{f+1})$\\
First step, $a<k$ & $X_k$ & $(X_a,X_{a+1})$\\
Last step, $b>k$ & $X_{k+1}$ & $(X_b,X_{b+1})$\\
\hline
\end{tabular}
\end{center}
The pairs use disjoint positions, even if root names repeat. For a
fixed specification, the graph index and the supplied names determine
all these roots. Indeed, $f+1<k$, the first-step pair can include
only $X_k$ of the two missing roots, and the last-step pair only
$X_{k+1}$. This also covers a direct edge.
With $e\in\{0,1,2\}$ extra names this gives, per specification across
all graphs, at most
\[
            q^{p-2+e}\bigl(O(q)/q^2\bigr)^{1+e}=O(q^{p-3})
\]
records. Each rectangle replaces $q^2$ choices by $O(q)$.
Applying the description bound to each graph and summing gives
\[
           q^p t^2\le O(shq^{p-3}),\qquad s=\Omega(q^3)
\]
since $t^2\ge h$. This finishes the lower bound over a fixed alphabet.

\paragraph{Why count walks?}
Fix all roots except $F=X_{k+1}$, let $G=X_k$ and take $i=j=1$.
For at least $q/2$ choices of $F$ the payload is the same $J_{c,c}$.
A product gate can append this one letter to the shared word
\[
      B_{k-3}\sep B_{k-2}\sep B_{k-1}\sep W_G x .
\]
In an interior period, start with the first three blocks including
their two intervening separators. Append $\sep W_G x$, then $J_{c,c}$,
then $yW_F\sep B_{k+1}\sep$ in three steps. The separator counts
are $2,3,3,5$. The two-separator child can split between its
separators. Thus this is a crossing from the proof of \Cref{lem:cross}.
The same middle step can serve at least $q/2$ cells in one graph,
with $F$ selected by the last step. The bound on the number of reports
applies to the description of the whole graph.

\subsection{The binary encoding}\label{binary}

\begin{proof}[Proof of \Cref{thm:lower}]
Encode the letters by distinct binary words of one constant
length, using a prefix tree per source and going directly to the
targets on the last bit. Every new node lies on a path between
original states, preserving strong connectivity. The binary NFA has
$O(qt)$ states and $\Theta(q^2t^2)$ transitions since distinct
jump edges give distinct last edges of their codes.

A fixed transducer buffers code prefixes, emits letters on
completion and rejects invalid codes. Given a
circuit for the binary language, compute at each gate the matrix
of output languages between transducer states. For a bit use
the transition outputs with $\one$ for no emission and $\zero$
for no transition. Use $I$ at $\one$, the zero matrix at $\zero$,
and matrix union, product and star at the corresponding gates.
Induction on the gates proves this construction, since a transducer
run on a concatenation splits at a buffer state and a run on a star
splits into a finite sequence of such runs. The number of buffer
states is constant, so \Cref{matrices} gives constant overhead per gate.
The entry from empty buffer to empty buffer at the output gives
exactly $L$. Thus every circuit for the binary language needs $\Omega(q^3)$ gates.

Choose $h$ maximal with $qt\le c n$ for a sufficiently small
absolute constant $c>0$. Consecutive values of $qt$ have bounded
ratio, so $qt=\Theta(n)$, $h\sim\log n$ and
$t=\Theta(\sqrt{\log n})$. The state count is at most $n$,
and $q^3=\Theta(n^3/(\log n)^{3/2})$, as required.
\end{proof}

\clearpage
\pdfbookmark[1]{References}{refs}
\bibliographystyle{plainnat}
\bibliography{references}

\end{document}